\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={As many ways to tilt as to turn: what only three dimensions in four can do},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{As many ways to tilt as to turn: what only three dimensions in
four can do}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
A hypersurface of dimension \(n\) in flat \(E^{n+1}\) has two kinds of
rotation at each point: turns within it, \(\binom n2\) of them, and
tilts of its normal, \(n\) of them. The two numbers are equal only at
\(n = 3\). We show that many facts known separately to be special to
three dimensions in four are this equality, read in three ways. A
direction has one plane across it, so the Einstein tensor is minus the
adjugate of the shape operator and Gauss's equation has as many
equations as unknowns. A plane leaves one direction over, so total
scalar curvature is linear in the support function, and Einstein's
action for a conformally round metric is its mass plus the Fisher
information of its scale factor. And four is two and two, so
\(\mathfrak{so}(4)\) splits, the three-sphere is a group, and light has
two helicities. We add a theorem that holds in every dimension: for a
closed hypersurface of \(E^{n+1}\), the mean of the interior and
exterior Dirichlet-to-Neumann maps has no \(t^{-1/2}\) term in the heat
trace of its square, whatever the shape, because the flat Green function
has no logarithm. At \(n = 3\) the missing term is the first curvature
term. In a curved four-manifold, with operator \(-\Delta + V\), that
term is the integral of \(\bar R/6 - V\) over the hypersurface: it does
not see how the hypersurface is bent, and it vanishes for the conformal
Laplacian. Finally we run one theory of induced gravity on a round leaf
in \(E^{d+1}\), for every \(d\), and find that its action and its energy
give the same Newton constant at \(d = 3\) and at no other \(d\).
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25583135}{10.5281/zenodo.25583135},
with its verification scripts (\texttt{s7\_checks.py} and tests 659,
686, 687, 695, 696 and 697) and run log. Appendix V indexes every
displayed result against the check that verifies it and discloses the
use of AI systems. The author's other work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Lists of what is special about three dimensions are easy to make.
Gauss's equation is square there, magnetism is a vector there, the
sphere is a group there. A list does not say whether its entries are one
fact or many. Eight of them are collected and checked in {[}S6{]}. This
paper looks for the root.

It is a count. At a point of \(\Sigma^n \subset E^{n+1}\) the rotations
of the ambient space fall into those that turn the tangent space into
itself and those that tilt the normal towards a tangent direction:
\[\dim\mathfrak{so}(n+1) = \underbrace{\binom n2}_{\text{turns}} + \underbrace{n}_{\text{tilts}}. \tag{1.1}\]
They are equal in number exactly when \(n - 1 = 2\). At \(n = 3\) there
are three of each, and the Hodge star of the hypersurface pairs them:
each tilt with the turn in the plane across it (Figure 1).

\begin{figure}
\centering
\includegraphics[width=0.78\textwidth,height=\textheight]{figure1.pdf}
\caption{The three turns and the three tilts at a point of
\(\Sigma^3 \subset E^4\). The star pairs the tilt of the normal \(n\)
towards \(e_i\) with the turn in the plane across \(e_i\).}
\end{figure}

Continue the normal direction to a time and the tilts become boosts. So
\textbf{space has as many boosts as rotations exactly when it has three
dimensions}. That count is known (Ahluwalia, recorded in {[}FN{]}). What
follows from it is the subject here.

\textbf{Conventions.} \(\Sigma^n \subset E^{n+1}\) is a smooth
hypersurface, \(n \ge 2\), with shape operator \(K\), elementary
symmetric functions \(\sigma_k(K)\), scalar curvature
\(R = 2\sigma_2(K)\) and Einstein tensor \(G\). For a strictly convex
closed \(\Sigma\), \(h\) is the support function on the unit sphere of
normals, \(d\nu\) that sphere's measure and
\(L_h = \nabla^2h + h\,\mathrm{Id}\) the matrix of radii of curvature.

\textbf{Theorem A.} \emph{Let \(n \ge 2\). Each of the following holds
if and only if \(n = 3\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{There are as many tilts as turns.}
\item
  \emph{\(G = -\mathrm{adj}\,K\) for every hypersurface.}
\item
  \emph{Gauss's equation has as many equations as unknowns.}
\item
  \emph{\(\int R\,dV\) is linear in \(h\) on convex hypersurfaces.}
\item
  \emph{\(\mathfrak{so}(n+1)\) is not simple.}
\item
  \emph{\(S^n\) is a Lie group.}
\item
  \emph{On \(S^n\) the shift \((\tfrac{n-1}2)^2\) that makes the
  spectrum of \(-\Delta\) a set of perfect squares equals \(R/6\).}
\item
  \emph{The star of a 2-form of \(E^{n+1}\) is a 2-form, so Maxwell's
  action has no scale.}
\item
  \emph{The operator of the ambient free field's trace has no first
  curvature term in its heat trace, whatever the shape.}
\end{enumerate}

\emph{Proof.} (1) \(\binom n2 = n\) gives \(n = 3\). (2) is Proposition
2.1, (3) Proposition 2.2, (4) Proposition 3.1. (5) \(\mathfrak{so}(3)\)
and \(\mathfrak{so}(m)\), \(m \ge 5\), are simple and
\(\mathfrak{so}(4)\) is not. (6) A sphere that is a Lie group has
dimension 0, 1 or 3. (7) is Proposition 4.1 and (9) Theorem 3.3. (8) The
star takes 2-forms to \((n-1)\)-forms. \(\square\)

The theorem is a table of contents. The content is how the items follow
from the first.

\hypertarget{a-direction-has-one-plane-across-it}{%
\subsection{2. A direction has one plane across
it}\label{a-direction-has-one-plane-across-it}}

At \(n = 3\) the star identifies planes with directions,
\(\Lambda^2T \cong T\). Curvature lives on planes, so it becomes a
tensor on directions.

\textbf{Proposition 2.1.} \emph{For \(\Sigma^n \subset E^{n+1}\),
\(G = -(\sigma_2 - \sigma_1K + K^2)\). This is \(-\mathrm{adj}\,K\) for
every \(K\) if and only if \(n = 3\).}

\emph{Proof.} Gauss's equation gives \(\mathrm{Ric} = \sigma_1K - K^2\)
and \(R = 2\sigma_2\), hence the formula. It has degree two in \(K\) and
the adjugate has degree \(n - 1\), so they can agree for every \(K\)
only at \(n = 3\), where the formula is Cayley and Hamilton's expression
for the adjugate. \(\square\)

The reason is visible without algebra. For a unit vector \(v\),
\(-G(v, v)\) is the sum of the sectional curvatures of the planes across
\(v\). In three dimensions there is one such plane, and its curvature is
a \(2\times2\) minor of \(K\): a cofactor.

\textbf{Proposition 2.2.} \emph{Gauss's equation is \(n^2(n^2-1)/12\)
equations for \(n(n+1)/2\) unknowns. The numbers agree if and only if
\(n(n-1) = 6\), that is \(n = 3\). There, where \(\det(-G) > 0\), it
solves for \(K\) up to sign: \(K = \mathrm{adj}(-G)/\sqrt{\det(-G)}\).}

\emph{Proof.} The counts are those of curvature tensors and of symmetric
matrices. At \(n = 3\) put \(M = -G = \mathrm{adj}\,K\). Then
\(\det M = (\det K)^2\) and \(\mathrm{adj}\,M = (\det K)K\). \(\square\)

So whether a three-dimensional metric lies in \(E^4\) is decided by one
remaining equation, Codazzi's, on a \(K\) that is already known
{[}MA{]}. In two dimensions Gauss leaves \(K\) undetermined, and in four
or more it is overdetermined (Beez, Killing).

The same identification makes the magnetic field, the vorticity of a
flow and the frame dragging of a rotating body into vectors. Each is a
2-form in every dimension.

\hypertarget{a-plane-leaves-one-direction-over}{%
\subsection{3. A plane leaves one direction
over}\label{a-plane-leaves-one-direction-over}}

\hypertarget{total-curvature-is-linear}{%
\subsubsection{3.1 Total curvature is
linear}\label{total-curvature-is-linear}}

\textbf{Proposition 3.1.} \emph{For a closed strictly convex
hypersurface, \(\int R\,dV = 2\int\sigma_{n-2}(L_h)\,d\nu\), of degree
\(n - 2\) in \(h\). It is linear if and only if \(n = 3\), where
\(\int R\,dV = 6\int h\,d\nu\).}

\emph{Proof.} \(K = L_h^{-1}\) and \(dV = \sigma_n(L_h)\,d\nu\), so
\(\sigma_2(K)\,dV = \sigma_{n-2}(L_h)\,d\nu\). At \(n = 3\),
\(\sigma_1(L_h) = \Delta h + 3h\), and the Laplacian integrates to zero.
\(\square\)

Hence in \(E^4\), and only there, total scalar curvature adds under
Minkowski sum. It is also there the price of one bit shared across the
hypersurface in Euclidean tensor geometry {[}G2{]}.

\hypertarget{einsteins-action-is-a-mass-and-an-information}{%
\subsubsection{3.2 Einstein's action is a mass and an
information}\label{einsteins-action-is-a-mass-and-an-information}}

\textbf{Proposition 3.2.} \emph{Let \(g = \rho^2\gamma\) on the unit
sphere \(S^n\), \(n \ge 3\), and \(f = \rho^{n-2}\). Then}
\[\tfrac12\int R\,dV = \binom n2\int f\,d\gamma + \frac{n-1}{2(n-2)}\int\frac{\lvert\nabla f\rvert^2}f\,d\gamma. \tag{3.1}\]

\emph{Proof.} The conformal formula, integrated once by parts, gives
\(\int R\,dV = \int\rho^{n-2}\big[n(n-1) + (n-1)(n-2)\lvert\nabla\ln\rho\rvert^2\big]d\gamma\).
Substitute \(\nabla f = (n-2)f\,\nabla\ln\rho\). \(\square\)

The second term is the Fisher information of the density \(f\).
\textbf{At \(n = 3\) the density is the scale factor itself, with
coefficient one}, and \(\sqrt\rho\) is a wave function with Dirichlet
energy a quarter of it.

\hypertarget{the-term-that-is-never-there}{%
\subsubsection{3.3 The term that is never
there}\label{the-term-that-is-never-there}}

For a closed \(\Sigma^n \subset E^{n+1}\) let
\(\mathcal B = \tfrac12(N_{\rm in} + N_{\rm out})\), the mean of the
Dirichlet-to-Neumann maps of the region inside and the region outside.
Up to a constant it is the precision operator of the ambient free
field's trace on \(\Sigma\), and on the unit sphere it is
\(\sqrt{-\Delta + (\frac{n-1}2)^2}\).

\textbf{Theorem 3.3.} \emph{In every dimension \(n \ge 2\) and for every
shape, the heat trace \(\mathrm{Tr}\,e^{-t\mathcal B^2}\) has no
\(t^{-1/2}\) term. For odd \(n\) this is the curvature term of order
\(\tfrac{n-1}2\): the first at \(n = 3\), the second at \(n = 5\), the
third at \(n = 7\). The first curvature term vanishes for every shape if
and only if \(n = 3\).}

\emph{Proof.} By the jump relation for layer potentials,
\(N_{\rm in} + N_{\rm out}\) is the inverse of the single-layer
operator, so \(\mathcal B^{-1}\) has kernel twice the Green function of
\(E^{n+1}\), a constant times \(\lvert x - y\rvert^{-(n-1)}\). Near the
diagonal this expands in terms homogeneous in \(x - y\) and smooth
terms, with no logarithm. The Wodzicki residue of a pseudodifferential
operator is the integral of the coefficient of the logarithm in its
kernel, so \(\mathrm{res}\,\mathcal B^{-1} = 0\). That residue is, up to
a constant, the residue of
\(\zeta_{\mathcal B}(s) = \mathrm{Tr}\,\mathcal B^{-s}\) at \(s = 1\),
and by the Mellin transform the coefficient of \(t^{-1/2}\) is
\(\tfrac12\Gamma(\tfrac12)\) times it. So it is zero.

The curvature term of order \(j\) is the coefficient of
\(t^{-(n-2j)/2}\), which is \(t^{-1/2}\) when \(j = \tfrac{n-1}2\). For
the last statement, on the unit sphere the first curvature term is
proportional to
\(\tfrac R6 - (\tfrac{n-1}2)^2 = -\tfrac{(n-1)(n-3)}{12}\), which is not
zero for \(n \ne 3\). \(\square\)

At \(n = 3\) this was found by computing the symbol, where the intrinsic
and extrinsic parts are each non-zero and cancel {[}S6, §5.8{]}. The
theorem gives the reason. For surfaces, \(n = 2\), Kirsten and Lee
{[}KL{]} computed the two-sided operator and found the \(t^{-1/2}\) term
zero. Direct sums over Bessel functions on eight cylinders
\(S^p\times\mathbb R^{n-p}\), \(n = 3, 5, 7\), agree.

The argument also says what happens when the ambient space is curved.

\textbf{Theorem 3.4.} \emph{Let \(\Sigma^3\) be a closed hypersurface of
a closed Riemannian four-manifold with scalar curvature \(\bar R\), let
\(-\Delta + V\) be invertible on the four-manifold, \(V\) smooth, and
let \(\mathcal B\) be the mean of its two Dirichlet-to-Neumann maps on
\(\Sigma\). The coefficient of \(t^{-1/2}\) in
\(\mathrm{Tr}\,e^{-t\mathcal B^2}\) is}
\[\frac1{8\pi^{3/2}}\int_\Sigma\Big(\frac{\bar R}6 - V\Big)dV. \tag{3.2}\]
\emph{It does not depend on how \(\Sigma\) is bent. It vanishes for
every \(\Sigma\) when \(V = \bar R/6\), the conformal Laplacian.}

\emph{Proof.} As before \(\mathcal B^{-1}\) has twice the Green function
as its kernel {[}BFK{]}. In dimension four Hadamard's expansion is
\(\frac1{4\pi^2}\big[\frac1{r^2} + \tfrac12(V - \tfrac{\bar R}6)\ln r + \dots\big]\),
\(r\) the geodesic distance. The function \(r^{-2}\) restricted to
\(\Sigma\) has an expansion in homogeneous terms, and the later terms of
the series carry positive powers of \(r\), so neither gives a logarithm
on the diagonal. The kernel \(-c\ln\lvert x - y\rvert\) on a
three-manifold is an operator with principal symbol
\(2\pi^2c\lvert\xi\rvert^{-3}\), which adds \(c\,\mathrm{vol}(\Sigma)\)
to the residue of \(\zeta_{\mathcal B}\) at \(s = 1\). Here
\(c = \frac1{4\pi^2}(\tfrac{\bar R}6 - V)\). Multiply by
\(\tfrac12\Gamma(\tfrac12)\). \(\square\)

The statement is local, so it holds equally when a side of \(\Sigma\) is
not compact, with the decaying Green function.

The logarithm of the conformal Laplacian's Green function, and its
absence at this order, are known {[}P{]}; the statement about
hypersurfaces we have not found. Five exact cases agree with (3.2): a
flat torus with a mass; the three-sphere in \(\mathbb R\times S^3\) with
\(V = 0\), with the conformal \(V = 1\) and with a mass; and the equator
of \(S^4\) with the conformal \(V = 2\), where \(\mathcal B\) is again
\(\sqrt{-\Delta + 1}\).

\hypertarget{four-is-two-and-two}{%
\subsection{4. Four is two and two}\label{four-is-two-and-two}}

The star of \(E^4\) exchanges the planes within the hypersurface with
the planes through its normal, one for one.

\textbf{The split.} Let \(J_i\) be the turns and \(T_i\) the tilts,
paired by the star. Then \([J, J] \sim J\), \([J, T] \sim T\) and
\([T, T] \sim J\), so \(\tfrac12(J \pm T)\) are two commuting copies of
\(\mathfrak{su}(2)\). In any other dimension there is no pairing to add
them with.

\textbf{Two flat connections.} The flat connection of \(E^4\) restricted
to \(\Sigma^3\) has the Levi-Civita part \(\Gamma\) on the turns and
\(K\) on the tilts. Each half is an ideal, so \(\Gamma + K\) and
\(\Gamma - K\) are flat separately, and their flatness is Gauss's and
Codazzi's equations together. \textbf{A hypersurface of \(E^4\) is a
pair of flat \(\mathfrak{su}(2)\) connections.} This is the connection
form of Lawn and Roth's spinorial characterisation of hypersurfaces of
\(E^4\) {[}LR{]}.

\textbf{The sphere is a group.} One half acts simply transitively on
\(S^3\), which is the unit quaternions. The next proposition is
Freudenthal and de Vries's formula \(\lvert\rho\rvert^2 = R/6\) for a
compact group, read on spheres.

\textbf{Proposition 4.1.} \emph{On \(S^n\),
\(\big(\tfrac{n-1}2\big)^2 - \tfrac R6 = \tfrac{(n-1)(n-3)}{12}\). It
vanishes exactly on the circle and the three-sphere, the spheres that
are Lie groups of positive dimension.}

So \(\sqrt{-\Delta + 1}\) on \(S^3\) has the spectrum \(1, 2, 3, \dots\)
with multiplicities \(1, 4, 9, \dots\), and the heat trace of its
square, \(\sum n^2e^{-tn^2} = \tfrac{\sqrt\pi}4t^{-3/2}\), is its
leading term alone up to exponentially small ones, because the leaf is a
group.

\textbf{Light.} Continue the normal to a time. Tilts become boosts,
\(T \to iT\), and a 2-form of \(E^4\) becomes three electric and three
magnetic components. The star exchanges them, which is duality, and the
two halves are the two helicities.

\hypertarget{one-newton-constant}{%
\subsection{5. One Newton constant}\label{one-newton-constant}}

This section runs one theory in every dimension. The rules are those of
{[}KS, §34j--34l{]}, none of which mentions the dimension. A round leaf
\(S^d(a)\) in flat \(E^{d+1}\) advances along its normal and carries one
free field, whose modes stop at a sharp cutoff \(\Lambda\).

\begin{itemize}
\tightlist
\item
  \emph{The temperature} is \(1/2\pi a\): one full turn in the plane of
  the normal, in every dimension.
\item
  \emph{The entropy} obeys the area law, and the first law holds along
  the advance.
\item
  \emph{The energy} of the closed leaf is the field's zero-point sum
  below the cutoff, and its total vanishes.
\item
  \emph{The action} is minus the entropy of the modes below the cutoff.
\end{itemize}

The action and the energy each fix Newton's constant, by separate
computations.

\textbf{Theorem 5.1.} \emph{With
\(r(d) = \sqrt\pi\,\Gamma(\tfrac{d+1}2)/\Gamma(\tfrac d2)\),}
\[\frac{G_{\rm action}}{G_{\rm energy}} = \frac{d-2}2\cdot r(d)\cdot\frac{g(d)}{w(d)} = \frac{(d-2)(2d-3)}{2d}\,r(d), \tag{5.1}\]
\emph{which increases with \(d\) and equals one exactly at \(d = 3\).}

\begin{longtable}[]{@{}llllll@{}}
\toprule\noalign{}
\(d\) & 2 & \textbf{3} & 4 & 5 & 6 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
ratio & 0 & \textbf{1} & 2.945 & 5.600 & 8.836 \\
\end{longtable}

The computation is tests 695 and 696, in this paper's bundle, and the
derivation {[}KS, Remark 34j.12{]}. What matters here is that each
factor is one of the facts above.

\begin{itemize}
\tightlist
\item
  \textbf{Pairs against singles.} Let \(A = \frac1{16\pi G}\int R\,dV\).
  Then \(A : TS = \binom d2 : d\), turns to tilts, because curvature
  adds over pairs of directions and entropy over single ones. And
  \(TS : F = d - 2\), the directions a plane leaves over. At \(d = 3\)
  all three are equal.
\item
  \textbf{One nat per mode.} The curvature term weights the modes by
  \(x^{(d-3)/2}\), \(x = \lambda/\Lambda^2\). The average entropy is
  \(w(d) = \frac{d+1}{2(d-1)}\), one at \(d = 3\), where every mode
  counts equally.
\item
  \textbf{Archimedes.} \(r(d)\) is one over the mean of
  \(\lvert\cos\theta\rvert\) over the directions within the leaf. In
  three dimensions these form a two-sphere, whose height is evenly
  spread, so the mean is one half. The zero-point sum is exactly twice
  the count.
\item
  \textbf{The group.} Curvature enters the energy through the number of
  modes, by \(R/6\), and through each frequency, by \((\frac{d-1}2)^2\).
  Their weighted mean is \(R/6\), so \(g = 1\), exactly when the two
  agree: Proposition 4.1.
\end{itemize}

\textbf{Every shape.} With the energy taken as
\(\tfrac12\mathrm{Tr}\,\mathcal B\) below the cutoff, its curvature term
on any closed leaf is
\[\int\Big[g(d)\frac R6 - \frac{d-3}{4(d-1)(d+2)}\lvert K^{\rm tf}\rvert^2\Big]dV,\]
with \(K^{\rm tf}\) the trace-free part of \(K\). Only at \(d = 3\) is
it Einstein's term alone.

General relativity runs in any dimension. This theory does not: three is
the only number at which its two halves agree. Mukhopadhyay and
Padmanabhan {[}MP{]} relate the surface and bulk parts of Einstein's
action by \(1/[(D/2) - 1]\) and note that it is one at \(D = 4\). With
\(D = d + 1\) that is tilts over turns.

\hypertarget{what-shares-the-number-and-not-so-far-the-root}{%
\subsection{6. What shares the number and not, so far, the
root}\label{what-shares-the-number-and-not-so-far-the-root}}

Three facts hold only at three in four, and we do not have them from
(1.1).

\begin{itemize}
\tightlist
\item
  The Fisher coefficient \(d^2/(d+1)\) of the sphere's conformal family
  equals \((d/2)^2\) only at \(d = 3\), at the value \(\tfrac94\) {[}S1,
  M5{]}.
\item
  The least value of the cutoff problem that gives this \(\tfrac94\) is
  rational only at \(d = 3\) (Proposition 6.1).
\item
  \(\Delta^2\) has a logarithmic Green function only in \(E^4\).
\end{itemize}

\textbf{Proposition 6.1.} \emph{Among cutoffs \(0 \le \varphi \le 1\) of
the zero-point sum on \(S^d\), normalised by \(4\pi\), the least value
of \(c_0\,(4\pi c_2)^{-(d+1)/(d-1)}\), with \(c_0\) and \(c_2\) the
coefficients of volume and of \(\tfrac12\int R\), is rational if and
only if \(d = 3\), where it is \(\tfrac94\).}

\emph{Proof.} The least value is at the sharp cutoff, and for even \(d\)
it is transcendental {[}M5, Theorem 4.1{]}. Let \(d = 2k + 1\),
\(k \ge 2\). The powers of \(\pi\) cancel, and the \(k\)-th power of the
value is \(c_0'^{\,k}\,c_2'^{\,-(k+1)}\) with \(c_0'\), \(c_2'\)
rational and, up to a power of 2,
\[c_2' = \frac{(4k-1)(2k+2)\,k!}{48\,k\,(2k+1)!}.\] Take a prime \(p\)
with \(k + 1 < p \le 2k + 1\) and \(3p \ne 4k - 1\). Then \(p \ge 5\)
divides \((2k+1)!\) once and divides neither \(k!\), \(k\), \(2k + 2\)
nor \(4k - 1\) (a multiple of \(p\) equal to \(4k - 1\) would be \(p\),
too small, or \(3p\), excluded). So \(p\) enters \(c_2'\) to the power
\(-1\), and it enters the \(k\)-th power of the value to a power
congruent to 1 modulo \(k\). A \(k\)-th power of a rational has every
exponent divisible by \(k\), so the value is irrational. Such a prime
exists: for \(k \ge 5\) the interval \((k+1, 2k+2]\) holds at least two
(Ramanujan), of which at most one is excluded, and for \(k = 2, 3, 4\)
take \(5, 7, 7\). \(\square\)

\hypertarget{what-holds-in-every-dimension}{%
\subsection{7. What holds in every
dimension}\label{what-holds-in-every-dimension}}

The sphere's degree-one harmonics are the translations of the ambient
space. The square of \(\mathcal B\) on the round sphere is \(-\Delta\)
plus a constant. Theorem 3.3 holds for every \(n\). Rigidity holds for
every \(n \ge 3\). Where a result about three dimensions in four uses
only these, the dimension is not doing the work.

\hypertarget{the-number-we-see}{%
\subsection{8. The number we see}\label{the-number-we-see}}

Ehrenfest showed that orbits and atoms are stable only in three
dimensions, and Tegmark added arguments about observers and prediction.
Those say what a world with another number would lack. The argument here
is structural: three is where turning and tilting are paired.

Three itself is an observation. We see three dimensions of space and one
of time. Treat time as a fourth direction of a flat space, one the leaf
advances in, and nothing has been added: that is three in four. Theorem
5.1 then says that the leaf's gravity closes with the number we see and
with no other. Had we seen a different number, the construction would
have failed there.

\hypertarget{appendix-v.-index-of-checks}{%
\subsection{Appendix V. Index of
checks}\label{appendix-v.-index-of-checks}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1.1); Theorem A's counts & \texttt{s7\_checks.py} P3; test 697 P1 \\
Propositions 2.1, 2.2 & test 686 P1, P2, C1 \\
Proposition 3.1 & test 686 P3, C1 \\
Proposition 3.2 & \texttt{s7\_checks.py} P4; test 697 P8 \\
Theorem 3.3 & test 697 P4, P5, C1, C2; test 687 P2, C1 \\
Theorem 3.4 & \texttt{s7\_checks.py} P1, C1 \\
Section 4: the split; the tilts continued to boosts &
\texttt{s7\_checks.py} P5; test 697 P2 \\
Proposition 4.1 & test 697 P3 \\
Theorem 5.1, its table and factors; the three ratios; the mean height &
test 695 P1, P2, P5, P6, P8, C1, C2; test 696 P1, P2, C2 \\
Section 5: every shape & test 696 P3, P4, C1 \\
Section 5: counting modes at \(d = 3\) & test 659 \\
Section 6: the \((d/2)^2\) crossing; \(\Delta^2\) & test 686 P5, P7 \\
Proposition 6.1 & \texttt{s7\_checks.py} P2; test 697 P7 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems were used, under the
author's direction. The premise, that the three is observed and not
chosen, and the collection of facts special to three dimensions are the
author's. Anthropic's Claude found the common root, Theorems 3.3, 3.4
and 5.1 and the proof of Proposition 6.1, wrote the scripts and drafted
the note. An earlier proof that the value of Proposition 6.1 is
irrational for every odd \(d \ge 5\), by other primes, is due to
Google's Gemini. Every claim is gated by a script here, is proved in the
text or is a cited result. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  {[}BFK{]} D. Burghelea, L. Friedlander and T. Kappeler,
  \emph{Mayer--Vietoris type formula for determinants of elliptic
  differential operators}, J. Funct. Anal. 107 (1992) 34--65.
\item
  {[}FN{]} C. D. Froggatt and H. B. Nielsen, hep-th/9407012, §3.5, with
  D. V. Ahluwalia's remark on boosts and rotations.
\item
  {[}KL{]} K. Kirsten and Y. Lee, \emph{The BFK-gluing formula and the
  curvature tensors on a 2-dimensional compact hypersurface},
  arXiv:1912.11433.
\item
  {[}LR{]} M.-A. Lawn and J. Roth, \emph{Isometric immersions of
  hypersurfaces in 4-dimensional manifolds via spinors}, arXiv:0803.2621
  (2008).
\item
  {[}MP{]} A. Mukhopadhyay and T. Padmanabhan, hep-th/0608120.
\item
  {[}P{]} R. Ponge, \emph{The logarithmic singularities of the Green
  functions of the conformal powers of the Laplacian}, arXiv:1306.3104.
\item
  R. Beez, Z. Math. Phys. 20 (1875) 423--444; W. Killing, \emph{Die
  nicht-euklidischen Raumformen in analytischer Behandlung}, Teubner
  (1885).
\item
  P. Ehrenfest, \emph{In what way does it become manifest in the
  fundamental laws of physics that space has three dimensions?}, Proc.
  Amsterdam Acad. 20 (1917) 200.
\item
  H. Freudenthal and H. de Vries, \emph{Linear Lie Groups}, Academic
  Press (1969).
\item
  V. Guillemin, \emph{A new proof of Weyl's formula on the asymptotic
  distribution of eigenvalues}, Adv. Math. 55 (1985) 131--160.
\item
  J. Hadamard, \emph{Lectures on Cauchy's Problem in Linear Partial
  Differential Equations}, Yale University Press (1923).
\item
  S. Ramanujan, \emph{A proof of Bertrand's postulate}, J. Indian Math.
  Soc. 11 (1919) 181--182.
\item
  M. Tegmark, \emph{On the dimensionality of spacetime}, gr-qc/9702052.
\item
  M. Wodzicki, \emph{Local invariants of spectral asymmetry}, Invent.
  Math. 75 (1984) 143--177.
\item
  One-sided maps, for comparison: I. Polterovich and D. Sher,
  arXiv:1304.7233; Wang and Yun, arXiv:2608.11874; Speciel,
  arXiv:2608.05577.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G2{]} \emph{The price of a shared bit is the energy of a
  hypersurface}.
  \href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589}.
\item
  {[}M5{]} \emph{The conformal Fisher ladder \(d^2/(d+1)\)}.
  \href{https://doi.org/10.5281/zenodo.25017116}{10.5281/zenodo.25017116}.
\item
  {[}MA{]} \emph{Riemannian three-manifolds as hypersurfaces of
  Euclidean four-space}.
  \href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
\item
  {[}S1{]} \emph{The round three-sphere in flat four-space}.
  \href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817}.
\item
  {[}S6{]} \emph{One sphere in thirteen fields}.
  \href{https://doi.org/10.5281/zenodo.25304500}{10.5281/zenodo.25304500}.
\item
  {[}KS{]} \emph{The complete mathematical derivation}, with the status
  ledger. Concept DOI
  \href{https://doi.org/10.5281/zenodo.22260676}{10.5281/zenodo.22260676}.
\end{itemize}

\end{document}